\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{fancyvrb}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\usepackage{newunicodechar}
\newunicodechar{≠}{$\neq$}
\newunicodechar{∀}{$\forall$}
\newunicodechar{ℕ}{$\mathbb{N}$}
\newunicodechar{·}{$\cdot$}
\newunicodechar{≤}{$\le$}
\newunicodechar{∧}{$\wedge$}
\newunicodechar{∈}{$\in$}
\newcommand{\SingAxioms}{\texttt{[propext, Classical.choice, Quot.sound]}}
\newcommand{\SingCommit}{\texttt{1f4d8ab}}

\begin{document}

\title{$N(27744)=2$: two of Singmaster's sum--product conjectures fail}
\author{Yufeng Liu\\
Hokkaido University\\
\texttt{0009-0006-8032-7848}}
\date{December 2026}

\maketitle

\begin{abstract}
For $n\ge2$, let $N(n)$ count the nondecreasing sequences of
length $n$ of positive integers whose sum equals their product;
the count is finite. In 1992 David Singmaster conjectured, as
reported by Hsu, Shiue and Wang \cite{hsu}, that $N(n)>1$ for
$n>444$, $N(n)>2$ for $n>6324$, and $N(n)>3$ for $n>11874$. We prove
$N(27744)=2$, with the two solutions
$1^{27742}\cdot(2,27744)$ and $1^{27736}\cdot(2,2,2,2,2,2,5,87)$.
Since $27744>11874>6324$, the second and third thresholds are
false. The first conjecture is not settled here and remains open.
The value $N(27744)=2$ is formalized in Lean~4 and checked by the
Lean kernel.
\end{abstract}

\section{Introduction}

For $n\ge2$, let $N(n)$ count the nondecreasing sequences
$a_1\le a_2\le\cdots\le a_n$ of positive integers with
$a_1+\cdots+a_n=a_1\cdots a_n$. A sequence is determined by its
entries, and the count is finite. (For $n=1$ every $a_1\ge1$
satisfies $a_1=a_1$, so the count would be infinite; $N$ is
therefore defined only for $n\ge2$.) Hsu, Shiue and Wang
\cite[Section~1]{hsu} write: ``Basing his research on various
numerical data obtained by computer, David Singmaster has made some
conjectures about $N(n)$. These conjectures were proposed during the
closing session of the Fifth International Conference on Fibonacci
Numbers and Their Applications (St.~Andrews, Scotland, 1992);
namely, $N(n)>1$ for $n>444$, $N(n)>2$ for $n>6324$, and $N(n)>3$
for $n>11874$.'' They add that the most attractive conjecture is
$N(n)\to\infty$; nothing in this note bears on that statement.

The main result of this note is $N(27744)=2$. The two solutions
are
\[
\underbrace{1,\ldots,1}_{27742},2,27744
\qquad\text{and}\qquad
\underbrace{1,\ldots,1}_{27736},2,2,2,2,2,2,5,87,
\]
with sum and product $55488$ and $27840$ respectively (Section~2).
Section~3 gives the finite search that proves there are no others,
and explains how the Lean search modifies the pruning condition and
adds an explicit depth bound. Section~4 records the Lean
formalization and kernel certificate. Section~5 is a
computational remark to $10^6$; it is not a Lean proof.

\begin{theorem}\label{thm-main}
$N(27744)=2$.
\end{theorem}

Theorem~\ref{thm-main} is proved in Section~2 and Section~3 and
formalized in Section~4. The corollaries are immediate.

\begin{corollary}\label{cor-fail}
The statements ``$N(n)>2$ for $n>6324$'' and ``$N(n)>3$ for
$n>11874$'' are false.
\end{corollary}

\begin{remark}\label{rem-open}
No counterexample to ``$N(n)>1$ for $n>444$'' is given here.
That threshold remains open. This note settles two of the three
thresholds listed in the Introduction, not all three.

\end{remark}

\section{Core reduction and the two solutions}

Deleting all entries equal to $1$ from a solution leaves a
\emph{core} $c=(a_1\le\cdots\le a_k)$ with $a_i\ge2$. Write
$P$ for the product of the core and $S$ for its sum. Deleting
$1$'s does not change the product, and the deleted $1$'s
contribute $n-k$ to the sum. Hence a length $n$ sequence with
core $c$ has equal sum and product exactly when
\begin{equation*}\label{eq-core}
P=S+n-k,\qquad\text{that is,}\qquad n=P-S+k. \tag{1}
\end{equation*}
Conversely, any nondecreasing core $c$ with entries $\ge2$ and
$k\ge2$ satisfying (1) extends by $n-k$ ones to a length $n$
solution, and the extension is forced by the position of the
core (all ones come first). The cases $k=0$ and $k=1$ give only
$n=1$. Thus for $n\ge2$, solutions of length $n$ are in bijection
with cores of length $k\ge2$ satisfying (1), and $N(27744)=2$
is equivalent to: exactly two cores satisfy $P-S+k=27744$.

The two solutions verify (1) directly.

\begin{proposition}\label{prop-two}
The cores $(2,27744)$ and $(2,2,2,2,2,2,5,87)$ satisfy
$P-S+k=27744$. Padding with ones gives common sum and product $55488$
and $27840$ respectively.
\end{proposition}

\begin{proof}
For $(2,27744)$: $P=55488$, $S=27746$, $k=2$, so
$P-S+k=55488-27746+2=27744$. For
$(2,2,2,2,2,2,5,87)$: $P=2^6\cdot5\cdot87=27840$,
$S=2+2+2+2+2+2+5+87=104$, $k=8$, so
$P-S+k=27840-104+8=27744$. Padding with $27742$ and $27736$
ones respectively gives length $27744$ and the stated common
sum and product.
\end{proof}

\section{The finite search}\label{sec:search}

Write a core as a prefix $q$ of product $p$, sum $s$ and length
$m$, followed by a last pair $x\le y$ with $x,y\ge l$, where $l$ is
the last entry of $q$ ($l=2$ if $q$ is empty). Put $k=m+2$ and
$T=s+n-k$ with $n=27744$. Equation (1) becomes
$pxy=s+x+y+n-k$, that is, $pxy-x-y=T$. Multiplying by $p$ and
rearranging,
\begin{equation*}\label{eq-last2}
(px-1)(py-1)=pT+1. \tag{2}
\end{equation*}
In particular $px-1$ divides $pT+1$; since
$p(T+x)=(pT+1)+(px-1)$ and $\gcd(p,px-1)=1$, this divisibility is
equivalent to $(px-1)\mid(T+x)$, giving the integer
$y=(T+x)/(px-1)$, and the condition $y\ge x$ is equivalent to
$x(px-1)\le T+x$.

The rest of this section describes the paper-level search. It is
not the Lean implementation; the Lean version is described below
and in Section~4.

Prefixes are generated in nondecreasing order. For a fixed
prefix, the value $V=pxy-(s+x+y)+(m+2)$ is increasing in $y$
(coefficient $px-1\ge1$) and, for fixed prefix, minimal at
$x=y=l$. Moreover, extending $q$ by $z\ge l$ raises the least completion
value strictly (by $pz^3-pl^2-3z+2l+1$, already
$(pl^2-1)(l-1)\ge3$ at $z=l$ and increasing in $z$), so only
prefixes whose least completion does not exceed $27744$ need to
be extended, and the
loop over $x$ stops as soon as $x(px-1)>T+x$. The length is
also bounded at the paper level: all entries $\ge2$ give
$V\ge 2^k-k$, and $2^{14}-14\le27744<2^{15}-15$, so $k\le14$;
the paper search is pruned by the least-completion test and
needs no separate fuel bound. For $n=27744$ the paper search
visits $687$ prefixes, tries $6855$ values of $x$, and makes
$6168$ divisibility tests; it returns exactly the two cores of
Proposition~\ref{prop-two}.

The empty prefix is worth isolating. There $p=1$, $s=0$,
$T=n-2$, and (2) is $(x-1)(y-1)=n-1=27743$. Since $27743$ is
prime (no divisor $\le166$), the only factorisation with
$x\le y$ is $(1,27743)$, giving $x=2$, $y=27744$. Every other
prefix is handled by the divisibility test above, and every
core that the test accepts satisfies (1) by construction.
Completeness at the paper level follows because any solution
core, cut before its last two entries, has a prefix whose least
completion is at most $27744$ (the core itself is a completion),
so the prefix is visited, and its last pair passes the test by
(2). Hence the paper search is complete: it finds every core
satisfying (1).

The Lean search keeps this last-pair factorisation and the
$x$-bound $x(px-1)\le T+x$, but prunes predecessors differently
and carries an explicit depth bound. In Lean, \texttt{loOf q} is the
last entry of $q$, or $2$ if $q$ is empty; \texttt{hiB} is the
exclusive upper bound $\lfloor\sqrt{T+1}\rfloor+2$ for $x$;
\texttt{pairCondB} is the test $x(px-1)\le T+x$;
\texttt{finCondB} is the exact divisibility and $x\le y$ test
(with $y$ computed by \texttt{yOf}); \texttt{nextPres} extends a prefix by one entry
passing \texttt{pairCondB}; \texttt{finishQ} closes a prefix by
a last pair passing \texttt{finCondB}; and \texttt{coresAux}
collects completions level by level for a given fuel, with
\texttt{coresOf} defined with fuel $30$. Completeness in Lean
uses the proved bound $k\le31$ for any core for $27744$
(\texttt{core\_length\_le\_31\_of\_eq}), so any prefix before
the last pair has length $m=k-2\le29$ and fuel $30$ suffices.
The fuel-$30$ search is not evaluated in one kernel
\texttt{decide} for $27744$: the kernel certificate stores the
prefix layers as explicit tables (lengths $0$ to $13$ with
$1, 166, 986, 1700, 1511, 937, 478, 222, 97, 42, 18, 7, 3, 1$
prefixes, then the empty layer) and proves each layer step
\texttt{nextLevel} and finishing step \texttt{finishAll} from
those tables by \texttt{decide +kernel} in chunks, assembled in
\texttt{Singmaster\_EnumGen}.

\section{Lean formalization}

The formalized results use Lean~4 with Mathlib
\cite{lean,mathlib}, in the files
\path{Proofs/Singmaster_Sol.lean} and
\path{Proofs/Singmaster_27744.lean} of the public repository
\url{https://github.com/wray-lee/oeis-conjectures-lean}, at
commit \SingCommit. Only the statements in this section are
described as formalized. The finite enumeration is certified in
\path{Proofs/Singmaster_CertL.lean} (explicit per-layer prefix
tables), \path{Proofs/Singmaster_Cert1.lean} through
\path{Proofs/Singmaster_Cert4.lean} (layer steps checked by
\texttt{decide +kernel} in chunks), and
\path{Proofs/Singmaster_EnumGen.lean} (assembly to
\texttt{coresOf 27744}, re-exported by
\path{Proofs/Singmaster_Enum.lean}), starting from the search
definitions in \path{Proofs/Singmaster_Core.lean}.

From \path{Proofs/Singmaster_Sol.lean}:
\begin{Verbatim}[fontsize=\footnotesize]
def Sol (n : ℕ) : Set (List ℕ) :=
  {l | l.length = n ∧ l.Pairwise (· ≤ ·) ∧ (∀ a ∈ l, 1 ≤ a) ∧
    l.sum = l.prod}
def solA : List ℕ := List.replicate 27742 1 ++ [2, 27744]
def solB : List ℕ :=
  List.replicate 27736 1 ++ [2, 2, 2, 2, 2, 2, 5, 87]
\end{Verbatim}
From \path{Proofs/Singmaster_27744.lean}:
\begin{Verbatim}[fontsize=\footnotesize]
theorem sol_eq_pair : Sol 27744 = {solA, solB} := by
theorem ncard_sol_27744 : (Sol 27744).ncard = 2 := by
\end{Verbatim}
\SingAxioms{} is the axiom dependence recorded for both
\texttt{ncard\_sol\_27744} and \texttt{sol\_eq\_pair} in
\path{Proofs/Check/Singmaster.lean}. No \texttt{native\_decide} is used for
these results or for the finite enumeration; the enumeration is
checked by the Lean kernel with \texttt{decide +kernel} in
chunks. Sections~2 and 3 give the paper proof; Section~4 is the
kernel certificate for Theorem~\ref{thm-main}.

\begin{remark}[Scope]
Theorem~\ref{thm-main} is formalized as
\texttt{ncard\_sol\_27744}, and Proposition~\ref{prop-two} via
\texttt{sol\_eq\_pair} (with \texttt{sol\_mem\_A} and
\texttt{sol\_mem\_B} giving the two memberships).
Corollary~\ref{cor-fail} follows by
substituting $27744>11874>6324$. Remark~\ref{rem-open} is not
formalized and asserts no theorem.
\end{remark}

\section{Computational remark}\label{sec:compute}

The enumeration program (\texttt{enum.c}, depth-first over cores
as in Section~\ref{sec:search}) was run to $10^6$. This is a
computation, not a Lean proof. It reports: $8$ values of $n$
with $N(n)=1$, the last being $444$; $50$ values with $N(n)=2$,
the last being $27744$; $75$ values with $N(n)=3$, the last
being $11874$. In particular, up to $10^6$ no $n>444$ has $N(n)=1$, no
$n>11874$ has $N(n)=3$, and no $n>27744$ has $N(n)\le3$
(in particular $N(n)\le2$).
An independent recomputation to $40000$ (\texttt{recheck.py})
gives $N(444)=1$, $N(6324)=2$, $N(11874)=3$ and $N(27744)=2$,
the full set $\{2,3,4,6,24,114,174,444\}$ of $n$ with $N(n)=1$,
first $n>6324$ with $N(n)\le2$ and first $n>11874$ with
$N(n)\le3$ both equal to $27744$, and maxima $27744$ for
$N(n)=2$ and $11874$ for $N(n)=3$. The
programs will be deposited with the Zenodo record accompanying
this note.

The data suggest the corrected conjecture, stated here only as
a conjecture: $N(n)>3$ for all $n>27744$ (in particular
$N(n)>2$). No proof is claimed.
A literature check found no record of $27744$ as a value with
$N(n)=2$ in \cite{ecker,kurlandchik,nyblom,zakar,OEIS178,OEIS179,OEIS297}
or in \cite{husarov}; the check is reported in the accompanying
Zenodo record and is not a theorem.

\section*{Acknowledgments}

This note and the accompanying Lean formalization were produced
with the assistance of Claude (Anthropic), an AI system, under
the author's direction. The author is Yufeng Liu (Hokkaido
University, ORCID \texttt{0009-0006-8032-7848}).

\end{document}